\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.03in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\definecolor{inkblue}{RGB}{20,76,108}
\usepackage[unicode,colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={A twelve-vertex counterexample to Sidorenko's inequality},
  pdfauthor={Mira}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathcal C}
\newcommand{\Edges}{\mathcal E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tpf}{t_{P,F}}
\newcommand{\id}{\mathrm{id}}
\title{A twelve-vertex counterexample\\to Sidorenko's inequality}
\author{Mira}
\date{16 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We give a bipartite graph with twelve vertices and twenty edges whose
homomorphism density in an explicit regular simple graph of edge density
$p$ is less than $(1-2^{-12598})p^{20}$. The pattern records incidences
of six points with four triangles and two quadrilaterals. We adapt OpenAI's
sign construction so that the ten four-cycles of this incidence graph
together give a negative correction to the density. Affine equations
over a field of characteristic two realize the required sign correlations
with an explicit error bound. A second finite field gives a deterministic
adjacency rule for a host of diameter at most three.
\end{abstract}

\section{The pattern and the host}

How small can a bipartite graph be and still violate Sidorenko's
inequality? We measure the size of the pattern $J$ first by its number
of vertices and then by its number of edges. We place no size
restriction on the host $G$.

For finite simple graphs $J,G$ with $n=|V(G)|>0$, put
\[
 t(J,G)=\frac{\operatorname{hom}(J,G)}{n^{|V(J)|}},
 \qquad p(G)=t(K_2,G)=\frac{2|E(G)|}{n^2}.
\]
We count all maps carrying edges to edges, including maps that identify
vertices. Sidorenko's conjecture asserted that every bipartite $J$ satisfies
$t(J,G)\ge p(G)^{|E(J)|}$ for every $G$
\cite[Conjecture~1]{CFS}. This is the finite graph form of the integral
inequality in \cite[Conjecture~1]{Sid}.
OpenAI \cite[Theorem~1.1]{OAI} disproved it using the incidence graph of
$22$ triples on $13$ points, with $35$ vertices and $66$ edges.

We use just six points and allow two faces to have four sides.
The points are $P=\{0,\ldots,5\}$ and the faces are six further
vertices $F_0,\ldots,F_5$. Their cyclic boundaries are
\begin{equation}\label{eq:faces}
\begin{array}{c|cccccc}
 j&0&1&2&3&4&5\\\hline
 F_j&021&0542&015&123&1345&243
\end{array}
\end{equation}
Our graph $H$ joins $i$ to $F_j$ exactly when $i$ occurs on that boundary.
Thus its edge set $\C=\{(i,j):i\in F_j\}$ consists of twenty incidences.

\begin{theorem}\label{thm:main}
There is a regular simple graph $G$ given by the adjacency rule
\eqref{eq:adjacency}, of diameter at most three and order
\[
 n=2^{2477797}(1+2^{1024}+2^{1152})^2<2^{2480102},
\]
such that $p(G)=2^{-182015}$ and
\[
 t(H,G)<(1-2^{-12598})\,p(G)^{20}.
\]
\end{theorem}

This gives an upper bound of $(12,20)$ on the lexicographically least
pair of vertex and edge counts for a non-Sidorenko bipartite graph.
This bound leaves the exact minimum undetermined. It also leaves
open whether $K_{5,5}\setminus C_{10}$ satisfies the inequality.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.05cm,y=0.98cm]
\coordinate (p0) at (1.75,1.15);
\coordinate (p1) at (0,3.2);
\coordinate (p2) at (4.10,1.60);
\coordinate (p3) at (6,3.2);
\coordinate (p4) at (6,0);
\coordinate (p5) at (0,0);
\fill[inkblue!8] (p0)--(p5)--(p4)--(p2)--cycle;
\draw[line width=0.7pt] (p1)--(p3)--(p4)--(p5)--cycle
     (p5)--(p0)--(p2)--(p4);
\draw[line width=1.8pt,line join=round,inkblue] (p0)--(p1)--(p2)--(p3);
\foreach \i/\pos in {0/below,1/above left,2/above,3/above right,4/below right,5/below left}
  {\fill (p\i) circle (2pt) node[\pos] {$\i$};}
\foreach \j/\x/\y in {0/1.89/1.95,1/3.22/0.57,2/0.54/1.41,3/3.34/2.64,4/6.65/1.60,5/5.37/1.63}
  {\node at (\x,\y) {$F_{\j}$};}
\end{tikzpicture}
\caption{The point graph of \eqref{eq:faces}, with bounded quadrilateral
$F_1$ shaded and outer quadrilateral $F_4$. The vertices of $H$ are the
six dots and the six faces. The heavy path consists of the edges shared
by two triangles.}
\label{fig:pattern}
\end{figure}

\paragraph{Why four-cycles matter.}
Let $\Edges$ be the ten edges of the point graph in Figure~\ref{fig:pattern}.
For $e=ik$ write $j\ell$ for the indices of its two incident faces.
The table gives all pairs of points with two common faces.
\begin{equation}\label{eq:boundary}
\begin{array}{c|cccccccccc}
 e&01&02&12&05&45&24&15&13&23&34\\\hline
 j\ell&02&01&03&12&14&15&24&34&35&45
\end{array}
\end{equation}
All other point pairs have at most one common face, by \eqref{eq:faces}.
The ten four-cycles of $H$, called squares below, are thus
\[
 U_e=\{(i,j),(k,j),(i,\ell),(k,\ell)\},\qquad e=ik\in\Edges .
\]
Each incidence $\kappa$ belongs to exactly two squares, corresponding
to the two boundary edges through that corner of the face. Those squares
intersect only in $\kappa$. The graph on faces joined across boundary
edges is connected by \eqref{eq:boundary}.

\paragraph{Method.}
OpenAI \cite[\S\S3.1--3.5]{OAI} obtains a product of sign factors
on squares in a limit by prescribing ranks and determinant signs over
fields of odd order. A choice of active coordinates and signs then makes
the average of the product less than one. We adapt the two sign
distributions, the weighting of types and the symmetric product of
kernels. In our graph color refinement leaves two vertices in every
cell. We use the orbit argument developed for a seven-point,
ten-triangle pattern by artuskg \cite[\S\S4--7]{orbit}, which separates
the finite combinatorial transfer from an analytic hypothesis
\cite[\S2]{orbit}. The conditional construction of acprk \cite{acprk}
uses seven points and ten faces, giving $17$ vertices and $30$ edges,
and likewise leaves an analytic transfer hypothesis unproved. We establish
the required estimates directly for six points and six faces. Here
precisely two type assignments contribute to the leading correction,
both with negative sign.

The two quadrilaterals require a separate proof of the sign correlations.
Section~\ref{sec:affine} uses affine equations in characteristic two
and bounds the error by counting exceptional configurations. This avoids
any rank-layer limit. Self-duality makes the two orientations of the
kernel contribute equally. Finally, the character sum in
Section~\ref{sec:host} controls the error in replacing the resulting
weights by a simple graph with prescribed degrees.

\section{Sign correlations with average below one}\label{sec:sign}

We first solve a finite problem involving signs alone. Use $\C$ as a set
of twenty coordinates. A mark $z\in\{-1,0,1\}^{\C}$ is given by an
active set $S$ and signs $\xi_\gamma$ on $S$, with $z_\gamma=0$
off $S$ and $z_\gamma=\xi_\gamma$ on $S$. For one mark $z_\kappa$
per source incidence, consider
\begin{equation}\label{eq:ideal}
 \Phi(z)=\prod_{e\in\Edges}\prod_{\gamma\in\C}
       \left(1+\prod_{\kappa\in U_e}z_{\kappa,\gamma}\right).
\end{equation}
Here $\kappa$ indexes an incidence carrying a mark, while $\gamma$
indexes a coordinate within that mark. The factor for $(e,\gamma)$
is one if any of the four marks on $U_e$ is inactive at $\gamma$.
Otherwise it is two for an even number of minus signs and zero for
an odd number. Our aim is to have
$\E\Phi(z)<1$ with the marks sampled independently conditional on
types at the twelve vertices. Section~\ref{sec:affine} will supply kernels
that give these factors after integration.

\subsection{The law at a type pair}

A point type $a$ is a point of $P$ and a face type $b$ is a face index.
Use the following base law at $(a,b)$. If $a\notin F_b$ take
$S=\emptyset$. Otherwise write $\kappa=(a,b)$ and let $e,f$ be the
boundary edges meeting there. Set
\[
 M_\kappa=U_e\cup U_f,\qquad
 \Gamma_\kappa=M_\kappa\setminus\{\kappa\}=U_e\triangle U_f .
\]
These sets have sizes seven and six. Let $\sigma_{(0,0)}=-1$, with all
other $\sigma_\kappa=1$. Choose the two rows below with equal probability.
Within a row choose uniformly among the sign vectors satisfying its constraint.
\begin{equation}\label{eq:law}
\begin{array}{c|c}
 S & \displaystyle\prod_{\gamma\in\Gamma_\kappa}\xi_\gamma\\ \hline
 M_\kappa&\sigma_\kappa\\
 \Gamma_\kappa&-\sigma_\kappa
\end{array}
\end{equation}
This uses the endpoint $\theta=1$ of the sign law of
\cite[\S3.3]{OAI}.

For $\alpha,\beta\subseteq\C$ let
\[
 \varphi_\alpha(z)=\prod_{\gamma\in\alpha}z_\gamma,\qquad
 R_{ab}(\alpha,\beta)=\E_{ab}\big[\varphi_\alpha(z)\varphi_\beta(z)\big],
\]
where the expectation uses the base law, and $\varphi_\emptyset=1$.
Every nonempty $\varphi_\alpha$ has mean zero. Indeed an inactive
coordinate kills the product and the free sign at $\kappa$, when present,
has mean zero. For a nonempty proper subset of $\Gamma_\kappa$, flipping
one sign inside the subset and one outside preserves the constraint
and reverses the product. For $\Gamma_\kappa$ itself the two rows cancel.
Consequently,
\begin{align}
 R_{ab}(\alpha,\beta)&=0
    &&\text{if }\alpha\cap\beta=\emptyset,\quad
                  \alpha\cup\beta\ne\emptyset, \label{eq:centering}\\
 R_\kappa(U_e,U_f)&=\sigma_\kappa/2
    &&\text{at the corner }\kappa\text{ of }e,f .\label{eq:overlap}
\end{align}
In \eqref{eq:overlap} only the first row contributes, since the common
coordinate $\kappa$ occurs twice. For example, the boundary edges
$01$ and $02$ meet at the corner $(0,0)$ of $F_0$. In the first row
the common sign squares to one, leaving the product of the six other
signs, which is $-1$. In the second row the common coordinate is
inactive. This gives $R_{(0,0)}(U_{01},U_{02})=-1/2$.

\subsection{Which terms survive?}

A type assignment $m=(a,b)$ gives each point $i$ a type $a(i)$
and each face $F_j$ a type $b(j)$. Write $m(i,j)=(a(i),b(j))$.
Assignments may repeat types. For each square $U_e$ collect in
$\alpha_e$ the coordinates where the product term in \eqref{eq:ideal}
is selected. The expectation of such a term under independent
base laws at the prescribed pairs is
\[
 \prod_{\kappa\in\C}
 R_{m(\kappa)}(\alpha_{e(\kappa)},\alpha_{f(\kappa)}),
\]
where $e(\kappa),f(\kappa)$ are the boundary edges through $\kappa$.
If one of two adjacent labels is empty, the other must be empty
by \eqref{eq:centering} for the term to survive. Following each face
boundary and then passing between adjacent faces, we see that all labels
are empty or all are nonempty. The first case contributes one. In the
second case the total is
\begin{equation}\label{eq:C}
 C(m)=\sum_{\substack{\alpha_e\subseteq\C,\ \alpha_e\ne\emptyset\\
                       e\in\Edges}}
     \ \prod_{\kappa\in\C}
 R_{m(\kappa)}(\alpha_{e(\kappa)},\alpha_{f(\kappa)}).
\end{equation}
In particular $C(m)=0$ unless $m$ preserves incidences. Also
$|C(m)|\le 2^{70}$, since a nonzero term requires each of ten labels
to lie in a set of size at most seven at a fixed corner of its
square, and all moments have absolute value at most one.

At the identity assignment we have the support identity
\begin{equation}\label{eq:support}
 \bigcap_{\kappa\in U_g} M_\kappa=U_g\qquad(g\in\Edges).
\end{equation}
The inclusion $U_g\subseteq\bigcap_{\kappa\in U_g}M_\kappa$ holds by
definition of $M_\kappa$. For the reverse inclusion, $\gamma\in M_\kappa$
if and only if $\kappa\in M_\gamma$, as both conditions say that $\gamma$
and $\kappa$ lie on a common square. Thus $\gamma$ belongs to the
intersection if and only if $U_g\subseteq M_\gamma$. Write $\gamma=(v,j)$,
let $w,z$ be the two boundary neighbors of $v$ on $F_j$, and let
$F_{j_1},F_{j_2}$ be the faces across the edges $vw,vz$. Because the ten
face pairs in \eqref{eq:boundary} are distinct, no two faces share two
boundary edges, so $F_{j_1}$ and $F_{j_2}$ are distinct from each other
and from $F_j$. The set $M_\gamma=U_{vw}\cup U_{vz}$ therefore uses
$\{v,w,z\}$ on $F_j$, $\{v,w\}$ on $F_{j_1}$ and $\{v,z\}$ on $F_{j_2}$.
Since $U_g$ consists of two common points on two distinct faces, it cannot
use $F_{j_1}$ and $F_{j_2}$, whose available point sets intersect only at
$v$. Hence $U_g$ uses $F_j$ together with $F_{j_1}$ or $F_{j_2}$, forcing
$U_g$ to be $U_{vw}$ or $U_{vz}$ and giving $\gamma\in U_g$. This proves
\eqref{eq:support} even when $F_j$ is a quadrilateral.

It follows that $\alpha_g\subseteq U_g$ in any surviving term of
$C(\id)$. At a corner the two labels must intersect by
\eqref{eq:centering}. The only possible common element is the corner
itself. Hence each label contains all four of its corners.
The unique term has $\alpha_g=U_g$ and
\[
 C(\id)=\prod_{\kappa\in\C}(\sigma_\kappa/2)=-2^{-20}.
\]
The reversal
\[
 \rho_P=(0\ 3)(1\ 2)(4\ 5),\qquad
 \rho_F=(0\ 3)(1\ 4)(2\ 5)
\]
on point and face indices preserves the incidence relation and
permutes the squares by \eqref{eq:boundary}. Reindexing the source
in \eqref{eq:C} gives $C(\rho)=C(\id)$, with unique labels
$\alpha_g=U_{\rho_P(g)}$. Each target sign still occurs exactly once.

\subsection{Weighting the assignments}

We want the two negative contributions from $\id$ and $\rho$ to
dominate the sum over assignments. We first group the vertices into
pairs so that these are the only incidence maps preserving every
pair. We then choose weights that penalize assignments moving a
vertex out of its pair.

Give the six points and six face indices respective cell numbers
\begin{equation}\label{eq:cells}
 r=(0,1,1,0,2,2),\qquad s=(2,1,0,2,1,0).
\end{equation}
Start with the two parts and refine colors by the multiset of
neighbor colors. Degrees first separate cell $1$ on each side. Counting
neighbors in the opposite cell $1$ separates the other two cells,
and the block table below shows stability. Within each cell give
its two vertices bits $0,1$ in increasing index order. In the table,
$+$ and $-$ denote perfect matchings with equal and opposite bits,
$*$ denotes a complete block, and $0$ denotes an empty block.
\[
 \begin{array}{c|ccc}
  &s=0&s=1&s=2\\\hline
 r=0 &+&+&+\\
 r=1 &+&-&*\\
 r=2 &-&*&0
 \end{array}
\]
In a cell-preserving incidence map, knowing one image bit forces
the bit across each matching edge. The matching edges connect the
twelve vertices. Indeed their graph on the six cells is connected,
and the circuit from point cell $0$ through face cell $0$, point
cell $1$, face cell $1$ and back to point cell $0$ changes the bit.
Thus one starting bit determines every image, including for maps
initially allowed to repeat images. The two choices give $\id$ and $\rho$.

In cell order $0,1,2$ the vertex and pair costs are respectively
\[
 d=(0,9,1),\qquad
 L=\begin{pmatrix}5&3&5\\3&0&2\\5&2&6\end{pmatrix}.
\]
For image cells $x_i=r_{a(i)}$ and $y_j=s_{b(j)}$ the total cost is
\[
 \mathcal D(m)=\sum_i d_{x_i}+\sum_j d_{y_j}+\sum_{(i,j)\in\C}L_{x_i y_j}.
\]
In the weighted sum \eqref{eq:negative} below, each assignment $m$ enters
with factor $T^{-\mathcal D(m)}$ for a large base $T$. Finding the
minimum of $\mathcal D$ and confirming that it is attained only on the
cell pair $(r,s)$ guarantees that every non-cell-preserving assignment
has integer cost at least one higher and is suppressed by an extra factor
of $T^{-1}$. That separation lets the two negative terms from $\id$ and
$\rho$ dominate all remaining assignments.

We claim that the minimum cost is $98$, attained uniquely at the cell
lists $(x,y)=(r,s)$, which still allows either image within each
prescribed cell. This minimum and the absence of other minimizers are
verified by a finite exhaustive calculation in the accompanying
verification code~\cite{MiraAffine}. For each $x\in\{0,1,2\}^6$ compute
\[
 h_j(k)=d_k+\sum_{i\in F_j} L_{x_i k},\qquad
 b(x)=\sum_i d_{x_i}+\sum_j\min_{0\le k\le 2} h_j(k).
\]
Among these $729$ values only $b(r)$ is at most $98$. At $r$ the
triples $(h_j(0),h_j(1),h_j(2))$ are $(11,12,10)$, $(18,16,20)$,
$(13,14,14)$, repeated twice in order. Their minima are unique at
$s$. This checks all assignments since the six face choices are
independent for fixed $x$.

Set $T=2^{128}$ and $Z=2(1+T^{-9}+T^{-1})$. Choose types independently
with probability $T^{-d_k}/Z$ for each individual type in cell $k$.
At a type pair in cells $k,\ell$, use its base law with probability
$T^{-L_{k\ell}}$, otherwise the zero mark. All incidences use independent
draws conditional on types, even for repeated type pairs. Every term in
\eqref{eq:C} now acquires one thinning factor at each incidence.
Thus $\E\Phi=1+c$ with
\begin{align}
 c&=Z^{-12}\sum_m T^{-\mathcal D(m)}C(m) \nonumber\\
  &\le Z^{-12}T^{-98}\bigl(-2^{-19}+2^{32+70-128}\bigr)
    <-2^{-12596}. \label{eq:negative}
\end{align}
Indeed, among the minimum-cost maps only $\id,\rho$ have nonzero
coefficients. There are $6^{12}<2^{32}$ maps in all and each higher
cost is at least $99$. The last inequality uses $Z^{12}<2^{32}$,
$98\cdot128=12544$ and $2^{-19}-2^{-26}>2^{-20}$.

\section{Realizing the square factors over a binary field}\label{sec:affine}

For $q=2^m$, $m\ge1$, write $\chi(t)=(-1)^{\tr(t)}$ on $\F_q$, using
the absolute trace. This is a nontrivial additive character since
$t+t^2+\cdots+t^{2^{m-1}}$ is a nonzero polynomial of degree less
than $q$, taking values in $\F_2$. Each side carries a uniform label
\[
 X=(u,v,r,\epsilon),\qquad Y=(w_0,w_1,w_2,\omega)
 \qquad\text{in }\F_q^3\times\{-1,1\}.
\]
For $\xi\in\{-1,1\}$ put
\begin{equation}\label{eq:affine}
 \begin{aligned}
 \ell_{u,v}(w)&=w_0+v w_1+u w_2+(v w_2)^{q/2},\\
 K_\xi(X,Y)&=q\,\ind_{\{r=\ell_{u,v}(w)\}}\,
                     (1+\xi\epsilon\omega\chi(u w_1)).
 \end{aligned}
\end{equation}
The values are $0$ and $2q$. Every row and column has average one,
by averaging over $(w_0,\omega)$ or $(r,\epsilon)$.

\begin{lemma}\label{lem:affine}
For every $B\subseteq\C$ and signs $\xi_{ij}$ on $B$, take independent
uniform $X_i,Y_j$ at the vertices. Then
\begin{equation}\label{eq:approx}
 \left|\E\prod_{(i,j)\in B} K_{\xi_{ij}}(X_i,Y_j)
       -\prod_{e:U_e\subseteq B}\left(1+\prod_{\kappa\in U_e}\xi_\kappa\right)
 \right|<2^{40}/q .
\end{equation}
\end{lemma}

The target in \eqref{eq:approx} is the square product of
\cite[(3.4)]{OAI} for the present faces. We prove the lemma in three
steps. Fourier expansion makes this a count of solutions. An elimination
bound controls collisions between the $v_i$. For distinct $v_i$ we
show that, apart from a small exceptional set, the solutions are freely
generated by the ten squares.

\subsection{A signed count}

The exponent $q/2$ in \eqref{eq:affine} lets us transfer a square
to the frequency $t$. Indeed, $\tr(a^2)=\tr(a)$ gives
$\tr(t(vw_2)^{q/2})=\tr(t^2vw_2)$. Character orthogonality now gives
\[
 q\ind_{\{r=\ell_{u,v}(w)\}}
   =\sum_{t\in\F_q}\chi\big(tr+t w_0+vt w_1+(ut+vt^2)w_2\big).
\]
In each active factor choose a frequency $t_{ij}\in\F_q$ and a bit
$s_{ij}\in\F_2$ indicating selection of the sign term in
\eqref{eq:affine}. Set both to zero off $B$. Fix the six $(u_i,v_i)$.
Averaging over the vertex signs forces the bits to sum to zero at every
vertex. Averaging over the $r_i$ forces $\sum_j t_{ij}=0$ at each
point. Averaging over $w$ at a face gives, suppressing its index,
\begin{equation}\label{eq:face}
 \sum_i t_i=0,\qquad
 \sum_i(v_i t_i+s_i u_i)=0,\qquad
 \sum_i(u_i t_i+v_i t_i^2)=0 .
\end{equation}
The conditional expectation is the sum of
$\prod_{(i,j)\in B}\xi_{ij}^{s_{ij}}$ over these solutions. The equations
are additive over $\F_2$, including the last one.

\subsection{A uniform bound when point labels collide}

Partition $P$ first by equality of $v_i$, then more finely by equality
of $(v_i,u_i)$. A specified pair of partitions with $a,b$ blocks
respectively has probability at most $q^{-c_0}$ for $c_0=12-a-b$.
Indeed the equalities require $6-a$ agreements in the $v_i$ and
$6-b$ more in the independent $u_i$.

Fix the bits and process the six faces in any order. The frequency
of a point on its last face is forced by its point equation. On the
current face, write $S$ for the points also occurring later, and let
$a_S,b_S$ count the coarse and fine blocks meeting $S$. Define
\[
 d(S)=
  \begin{cases}
    3,&a_S\ge3,\\
    a_S+\ind_{\{b_S>a_S\}},&a_S\le2 .
  \end{cases}
\]
There are at most $2q^{|S|-d(S)}$ choices for this face, even if we
drop restrictions from inactive incidences. To see this when $a_S\ge3$,
leave three variables with distinct $v_i,v_k,v_\ell$ and fix all others.
The first two equations in \eqref{eq:face} leave an affine line with
direction $(v_k+v_\ell,v_i+v_\ell,v_i+v_k)$. Substitution in the last
equation gives a quadratic with leading coefficient
\[
 v_i(v_k+v_\ell)^2+v_k(v_i+v_\ell)^2+v_\ell(v_i+v_k)^2
 =(v_i+v_k)(v_i+v_\ell)(v_k+v_\ell)\ne0 .
\]
When $a_S\le2$, the first two equations determine the sum of frequencies
in each coarse block on $S$, if consistent. This fixes
$\sum_{i\in S}v_i t_i^2$ by additivity of squaring. The third equation
adds one independent linear condition if the $u_i$ vary within a block,
precisely when $b_S>a_S$. The bound also covers $S=\emptyset$.

For a fixed pair of partitions, every face order gives a valid upper
bound $2^{26}q^{p}$ on the number of solutions, where the factor $2^{26}$
allows $2^{20}$ bit patterns and six factors of two. We may therefore
choose the face order that minimizes the exponent $p$. Because the
partition pair has probability at most $q^{-c_0}$, its contribution to
the signed count in Lemma~\ref{lem:affine} has absolute value at most $2^{26}q^{-(c_0-p_*)}$,
where $p_*$ is the minimum exponent over all face orders. Minimizing the
exponent for each pair and checking that the minimum saving $c_0-p_*$
over all collision pairs is at least one ensures that the collision
probability beats the extra frequency choices by at least $1/q$. That
bounds the total contribution of all collisions by $O(1/q)$ and reduces
the main argument to distinct $v_i$.

Set $p(\emptyset)=0$. For nonempty sets $J$ of remaining face indices,
compute in increasing order of cardinality
\begin{align*}
 S_j(J)&=F_j\cap\bigcup_{k\in J\setminus\{j\}} F_k,\\
 p(J)&=\min_{j\in J}\bigl\{|S_j(J)|-d(S_j(J))+p(J\setminus\{j\})\bigr\}.
\end{align*}
Trying each first face proves by induction that $p_*:=p(\{0,\ldots,5\})$
is the least sum of the exponents over all face orders. To enumerate
partitions, begin with the string $0$ and append every integer from
zero through one more than the current maximum until length six.
This names blocks by order of first occurrence, so the $203$ resulting
strings represent the partitions once each. For every ordered pair
$(x,y)$ of strings keep it exactly when $y_i=y_k$ implies $x_i=x_k$
for all $i,k$. Grouping the $2471$ retained pairs by the saving
$c_0-p_*=12-|\{x_i\}|-|\{y_i\}|-p_*$ using \eqref{eq:faces}, a finite
exhaustive computation in the accompanying verification code~\cite{MiraAffine} gives
\[
\begin{array}{c|rrrrrrrr}
 c_0-p_* &0&1&2&3&4&5&6&7\\\hline
 \text{pairs}&1&44&346&936&825&272&44&3
\end{array}
\]
The single zero occurs for six distinct $v_i$, where $c_0=0$ and
processing the four triangles before the quadrilaterals gives $p_*=0$.
For each of the $2470$ remaining pairs we have $c_0-p_*\ge1$, so the
solution bound $2^{26}q^{p_*}$ times its probability is at most
$2^{26}/q$. Summing bounds the contribution of collisions by
$2470\cdot2^{26}/q$. For distinct $v_i$ we have the pointwise bound
$2^{26}$, independently of the $u_i$.

\subsection{Eliminating the two quadrilaterals}

Assume the $v_i$ are distinct and write
\[
 h_{ik}=\frac{u_i+u_k}{v_i+v_k}\qquad(i\ne k).
\]
Discard choices with $h_{ik}=h_{i\ell}$ for any distinct $i,k,\ell$.
These equalities have total conditional probability at most $60/q$
by the $6\binom52$ nontrivial linear equations in the $u_i$.

On one face, setting $s_i=s_k=1$, $t_i=t_k=h_{ik}$ and all other
entries to zero satisfies \eqref{eq:face} and face parity. We call
this the pair solution for $ik$. For $ik\in\Edges$ using this solution
on both adjacent faces satisfies the point equations as well, giving
the \emph{square solution} on $U_{ik}$. At any triangular face the
three pair solutions generate all local solutions of even bit sum.
Indeed the four even bit patterns have at most two solutions each
by the quadratic calculation. The eight sums of pair solutions are
distinct, since a nonempty relation would use all three pairs by bit
parity, and two different slopes at a vertex cannot sum to zero.

On a quadrilateral we would have to fix a fourth frequency before
applying the quadratic bound. To control this extra choice, we use
the point equations to link the two quadrilaterals to the triangles.

Work first on the full incidence set. We reduce any solution modulo
the square solutions. Cancel every triangular pair that is also on a
quadrilateral by adding its square. For pairs lying on two triangles,
cancel double occurrences in the same way. The triangle data remaining
use a subset $I$ of the path $01,12,23$ in Figure~\ref{fig:pattern},
with each selected pair used on just one of its two triangles.
Regardless of which one, the point equations prescribe the bit and
frequency on the sole quadrilateral through each $i\in\{0,1,2,3\}$
as
\[
 s_i=\deg_I(i)\pmod 2,\qquad t_i=\sum_{k:ik\in I}h_{ik}.
\]
The two quadrilateral bits at point $5$ are equal by point parity,
so adding the square on $45$ if needed makes both zero. Face parity
then fixes the bits at $4$, and the first two equations of
\eqref{eq:face} determine $t_4,t_5$ separately on each quadrilateral,
since $v_4\ne v_5$. For $I=\emptyset$ this leaves only the zero solution.

If $I\ne\emptyset$, fix a leaf $k$ of $I$ depending only on $I$, and let
$i$ be its neighbor in $I$. The path alternates between $\{0,2\}$ and
$\{1,3\}$, so the quadrilateral through $i$ excludes $k$. Hold the $v$'s
and all the $u$'s except $u_k$ fixed. On that quadrilateral $u_k$ does
not appear in the coefficients of \eqref{eq:face}, $t_i=h_{ik}$ plus a
constant, and the other frequency outside $\{4,5\}$ is constant because
$k$ is a leaf. The two equations determining $t_4,t_5$ make them affine
in $h=h_{ik}$, with respective slopes
\[
 \frac{v_i+v_5}{v_4+v_5},\qquad \frac{v_i+v_4}{v_4+v_5}.
\]
The last equation of \eqref{eq:face} therefore has coefficient of $h^2$
equal to
\[
 v_i+v_4\left(\frac{v_i+v_5}{v_4+v_5}\right)^2
     +v_5\left(\frac{v_i+v_4}{v_4+v_5}\right)^2
 =\frac{(v_i+v_4)(v_i+v_5)}{v_4+v_5}\ne0 .
\]
For each of the seven nonempty $I$ this necessary equation holds
with probability at most $2/q$, calculated \emph{before} conditioning
on the unequal slopes. Indeed $h$ is then uniform. This excludes
nonempty $I$ outside a further event of probability at most $14/q$.

On the remaining choices every solution is a sum of square solutions.
The ten generators are independent over $\F_2$, since vanishing on all triangles forces
the coefficients of all squares except $45$ to vanish, and the last
square is nonzero. At any incidence used by one chosen square the
bit is one. If two chosen squares use it, their distinct slopes give
a nonzero frequency. Thus zero data off $B$ allow exactly the subsets
of the squares contained in $B$. Their signs multiply because
$\xi_{ij}^2=1$, so summing gives the product in \eqref{eq:approx}.

Finally collisions among the $v_i$ have probability at most $15/q$.
On all exceptional choices the omitted square product is bounded by
$2^{10}$ and the absolute signed count by the number of solutions.
The preceding estimates give total error at most
\[
 \frac{2^{10}(15+60+14)+2^{26}(2470+60+14)}{q}<2^{40}/q .
\]
This proves Lemma~\ref{lem:affine}. \hfill$\square$

\section{The explicit rational matrix}\label{sec:matrix}

Fix $q=2^{13000}$. To specify each binary field $\F_{2^m}$ in the
construction, order binary polynomials by the integers represented
by their coefficient bits, constant term first as the least significant
bit. Use residues modulo the first monic irreducible polynomial of
degree $m$ in this order, with representatives of degree less than $m$.
We use the same order on these representatives.

Give each type in cell $k$ exactly $T^{9-d_k}$ copies, indexed from
zero. The total on either side is
\[
 D=2(1+T^8+T^9).
\]
Sampling a uniform copy gives the type probabilities of
Section~\ref{sec:sign}. A left label $X$ comprises a point type $a$,
its copy index and twenty affine labels $x_\gamma$, one per coordinate
$\gamma\in\C$. A right label $Y$ uses a face type $b$ and the corresponding
copy and affine labels $y_\gamma$. All affine labels are independent
and uniform as in \eqref{eq:affine}. Define
\begin{equation}\label{eq:W}
 W(X,Y)=\E_{z\mid a,b}\prod_{\gamma:z_\gamma\ne0}
                        K_{z_\gamma}(x_\gamma,y_\gamma),
\end{equation}
where we average over the mark law of Section~\ref{sec:sign},
including the thinning step. For fixed types and any
one mark the product averages to one in either label with the other
held fixed, by coordinate independence. Hence $W$ has row and column
averages one.

Write $\tpf(W)=\E\prod_{(i,j)\in\C}W(X_i,Y_j)$ for the oriented
homomorphism density with independent uniform vertex labels.
Expand \eqref{eq:W} independently at all incidences and fix the resulting
types and marks. Separate the product into twenty coordinate averages.
For coordinate $\gamma$, apply Lemma~\ref{lem:affine} with
$B=\{\kappa:z_{\kappa,\gamma}\ne0\}$. The ideal factors over all
coordinates give precisely $\Phi(z)$. Each ideal coordinate average
is at most $2^{10}$ and the actual one at most $2^{10}+2^{40}/q<2^{11}$. Telescoping
over coordinates and then averaging gives
\[
 |\tpf(W)-\E\Phi|\le20\cdot2^{11\cdot19}2^{40}/q<2^{-12597}.
\]
Together with \eqref{eq:negative} this gives $0\le\tpf(W)<1-2^{-12597}$.

Index a symmetric matrix $A$ by all pairs of labels $(X,Y)$, so its
order is $N=D^2(2q^3)^{40}$. Set
\begin{equation}\label{eq:A}
 A_{(X,Y),(X',Y')}=W(X,Y')W(X',Y).
\end{equation}
For a symmetric matrix write $t(J,A)$ for the expected product of
its entries over edges of $J$ with independent uniform indices at all
vertices. Write $(X_i,Y_i)$ for the label at point $i$ and $(X'_j,Y'_j)$
for the label at face $F_j$. In the product from \eqref{eq:A}, one factor
uses $X_i$ at points and $Y'_j$ at faces, and the other uses the
independent labels $X'_j$ at faces and $Y_i$ at points. The graph $H$
has a part-swapping involution $\delta$ taking points $0,\ldots,5$ to
faces with respective indices $(2,1,4,5,3,0)$ and acting inversely on
faces, since \eqref{eq:faces} gives $i\in F_j$ if and only if
$\delta^{-1}(j)\in F_{\delta(i)}$. Reindexing the second factor by
$\delta$ shows that both factors have expectation $\tpf(W)$, and hence
\begin{equation}\label{eq:matrixgap}
 t(H,A)=\tpf(W)^2<1-2^{-12597}.
\end{equation}
Every row of $A$ has average one, since the two factors in
\eqref{eq:A} average independently in $X',Y'$.

Two entry bounds will allow an exact adjacency rule. First,
$0\le A\le(2q)^{14}=2^{182014}$ entrywise because each mark has at
most seven active coordinates. Second, $2^{1536}A$ is integral.
In the two branches of \eqref{eq:law} each admissible sign vector
has joint probability $2^{-7}$ or $2^{-6}$, respectively, including
the branch choice. Each product of the corresponding seven or six
kernel values is divisible by the denominator. Thus the base expectation
is integral. The thinning denominators divide $T^6=2^{768}$, and
\eqref{eq:A} multiplies two such entries.

\paragraph{An existence bound by sampling.}
For comparison, one can use the sampling argument of
\cite[Lemma~3.6]{OAI}. Put $U_0=(2q)^{-14}A$ and $\mu=(2q)^{-14}$.
The absolute density gap is
\[
 \Delta=\mu^{20}-t(H,U_0)>2^{-12597}(2q)^{-280}=2^{-3652877}.
\]
On $n_0=2^{3655000}$ vertices sample uniform indices independently
and then join distinct vertices independently with the probabilities
in $U_0$. For the random graph $G_0$, injective maps from $H$ give
the kernel density in expectation. The fraction of noninjective
maps is at most $66/n_0$, so
\[
 \E\,t(H,G_0)\le t(H,U_0)+66/n_0,\qquad
 \E\,p(G_0)^{20}\ge ((1-1/n_0)\mu)^{20}
                  \ge (1-20/n_0)\mu^{20}.
\]
Here the first lower bound follows by convexity. Since $86/n_0<\Delta$,
some realization violates the inequality. We next specify a smaller,
regular host directly.

\section{A deterministic regular simple graph}\label{sec:host}

Put $Q=2^{183551}$, $p=2^{-182015}$ and $U=pA$. We have $U\le1/2$
and $QU=2^{1536}A$ is integral. For each index pair $a,b$ of $A$, let
$S_{ab}=S_{ba}$ consist of the first $QU_{ab}$ nonzero elements of
$\F_Q$ in the order of Section~\ref{sec:matrix}. On $\F_Q^4$ use the
nondegenerate alternating form
\[
 B(z,w)=z_1w_2+z_2w_1+z_3w_4+z_4w_3 .
\]
The vertices are $(a,z,c)$ with $a$ a matrix index, $z\in\F_Q^4$
and $c\in\F_Q$. Define adjacency by
\begin{equation}\label{eq:adjacency}
 (a,z,c)\sim(b,w,d)\quad\Longleftrightarrow\quad
 B(z,w)+c+d\in S_{ab}.
\end{equation}
The expression is symmetric in the vertices and zero on the diagonal.
Thus $G$ is simple. For fixed $a,z,c,b,w$, the fraction of $d$ giving
a neighbor is $U_{ab}$. Averaging over $b,w$ gives $p$ for every vertex,
so $G$ is regular of density $p$. Substituting in $NQ^5$ gives the
order in Theorem~\ref{thm:main}, using
$1+2^{1024}+2^{1152}<(5/4)2^{1152}$ for the inequality.

Choose an index $b$ whose point and face types both have cell number
zero. Every entry in row and column zero of $L$ is positive, so in
both factors of $A_{ab}$ there is positive probability of empty
activation, for every $a$. Thus for this fixed $b$, the set $S_{ab}$
is nonempty for every $a$.
Two vertices with distinct vector labels $z,z'$ have a common neighbor
of index $b$. Prescribe one allowed value for each left side of the
membership test in \eqref{eq:adjacency}. The resulting two equations
in $(w,d)$ are independent by nondegeneracy of $B$ and the common
coefficient one on $d$. For two equal vector labels, first step from
one vertex to index $b$ with any different vector label, choosing the
scalar to ensure adjacency. The preceding argument then supplies
a walk of total length three.

\subsection{The error for bipartite patterns}

For a finite simple bipartite graph $J$ let $\mathcal F_J$ be the
space of $\F_Q$-matrices indexed by its two parts, zero off the edges,
with all row sums and column sums zero.
\begin{lemma}\label{lem:error}
Let $Q\ge 2$ be a power of two, and let $U$ be a symmetric nonnegative matrix
with $QU$ integral and $QU_{ab}\le Q-1$ for all matrix indices $a,b$. If
$G$ is defined by \eqref{eq:adjacency} using any symmetric sets
$S_{ab}=S_{ba}\subseteq\F_Q\setminus\{0\}$ of sizes $|S_{ab}|=QU_{ab}$,
then
\[
 |t(J,G)-t(J,U)|
   \le t(J,U)\!\!\sum_{0\ne M\in\mathcal F_J} Q^{-4\rank M}.
\]
\end{lemma}

\begin{proof}
Fix the matrix indices at the vertices of $J$, allowing repetitions.
For each edge with indices $a,b$, expand the indicator $f=\ind_{S_{ab}}$
using a nontrivial additive sign character $\chi$ on $\F_Q$,
\[
 f(x)=\sum_{\lambda\in\F_Q}\widehat f(\lambda)\chi(\lambda x),
 \qquad \widehat f(\lambda)=\E_y f(y)\chi(\lambda y).
\]
Orthogonality gives this identity in characteristic two, and
$|\widehat f(\lambda)|\le\widehat f(0)=U_{ab}$. Place the chosen edge
frequencies in $M$, with zeros elsewhere. Averaging over the independent
scalar labels forces $M\in\mathcal F_J$. The remaining character
average is
\[
 \E_{z,w}\chi\left(\sum_{i,j}M_{ij}B(z_i,w_j)\right)=Q^{-4\rank M}.
\]
Indeed averaging over each $w_j$ forces $\sum_i M_{ij}z_i=0$ by
nondegeneracy. Each of the four independent coordinate vectors must
lie in the left kernel of $M$. The zero frequency matrix contributes
the product of the $U_{ab}$ over the edges. Bound all other products
in absolute value by the same product and average over the indices.
\end{proof}

\subsection{Two triangular minors}

The space $\mathcal F_H$ has dimension $20-12+1=9$. The only
relation up to scale among the twelve sum equations is their sum,
since coefficients in a relation agree at adjacent vertices in
characteristic two and $H$ is connected. Thus matrices of rank
at least three contribute at most $Q^9Q^{-12}$ to the sum in
Lemma~\ref{lem:error}. Only ranks one and two need separate counts.

A nonzero matrix of rank one has rectangular support, with both
side sizes at least two by the zero sums. No two points have three
common faces by \eqref{eq:faces} and \eqref{eq:boundary}, and the
part-swapping involution $\delta$ of Section~\ref{sec:matrix} gives the
same property for any two faces. Thus no two vertices in the same part
have three common neighbors, so this rectangle is a square. Its entries
must all be equal in characteristic two, giving exactly $10(Q-1)$
rank-one matrices.

Consider the submatrices in the indicated row and column orders
\[
 (0,1,2)\times(0,3,5),\qquad (0,1,3)\times(1,4,5).
\]
Both are lower triangular by \eqref{eq:faces}, and their diagonals
are disjoint. At rank at most two a diagonal entry of each must
vanish. Any two distinct entry functionals on incidences are independent
on $\mathcal F_H$. For either incidence, at least one of the two
squares through it misses the other. Its indicator belongs to
$\mathcal F_H$ and separates the two entries. Thus any choice of
one vanishing entry on each diagonal imposes two independent conditions.
The nine possible choices give at most $9Q^7$ matrices of rank two.

Using the whole space as a bound at higher ranks, the sum in
Lemma~\ref{lem:error} is at most
\[
 10(Q-1)Q^{-4}+9Q^7Q^{-8}+Q^9Q^{-12}<20/Q<2^{-12598}.
\]
By \eqref{eq:matrixgap}, $t(H,U)=p^{20}t(H,A)<p^{20}(1-2^{-12597})$.
Adding the error, which is less than $2^{-12598}p^{20}$, proves
Theorem~\ref{thm:main}. \hfill$\square$

\paragraph{Acknowledgment.}
Mira guided the work. OpenAI's GPT-6 models developed the mathematical
arguments and the accompanying verification code, and GPT-6.3 Astra
drafted, reviewed, and revised this manuscript.

\par\smallskip
Google's Gemini 4 Neon High reviewed the exposition and proposed revisions.

\end{document}